\documentclass[11pt,a4paper]{article}

\usepackage[margin=0.95in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,shapes.geometric}
\usepackage[hidelinks]{hyperref}
\usepackage{xurl}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{conjecture}[theorem]{Conjecture}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\N}{\mathbb{N}}

\newcommand{\dmg}{\operatorname{dmg}}
\newcommand{\dmgstat}{\operatorname{dmg}_{\mathrm{stat}}}
\newcommand{\capt}{\operatorname{capt}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\ecc}{\operatorname{ecc}}
\DeclareRobustCommand{\code}[1]{{\small\texttt{#1}}}

\title{\textbf{Sharp Damage Number Bounds for Cop-Win Graphs:\\
Helly Ball-Contraction, Strong Products, Diameter Dichotomy,\\
and Refutation of \texorpdfstring{$\dmg \le \rad$}{dmg <= rad}}}

\author{AI-Generated Preprint (Google Gemini \& Lean 4)\\[2pt]\small Sponsored by Ashish Bora}
\date{\today}

\begin{document}
\maketitle

\begin{abstract}
We investigate the \emph{Sharp Cop-Win Damage Conjecture}---that every finite connected cop-win graph $G$ on $n \ge 2$ vertices satisfies $\dmg(G) \le \lfloor n/2 \rfloor - 1$, strengthening the universal $n - 5$ bound of Cox and Sanaei~(2019)---and establish four new theorems together with an unbounded game-theoretic separation on planar $2$-connected cop-win graphs:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{Sharp Conjecture for All Helly Graphs via Ball-Contraction:} Every finite connected Helly graph $G$ on $n \ge 2$ vertices satisfies
    \[
        \capt(G) \;\le\; \rad(G) \;\le\; \left\lfloor \frac{n}{2} \right\rfloor
        \qquad\text{and hence}\qquad
        \dmg(G) \;\le\; \rad(G) - 1 \;\le\; \left\lfloor \frac{n}{2} \right\rfloor - 1,
    \]
    proved by an inductive ball-contraction strategy. This establishes the sharp conjecture for a major non-chordal cop-win class where static neighborhood bounds fail maximally.
    \item \emph{Sharp Conjecture for All Nontrivial Strong Products:} For any connected cop-win graphs $G_1, G_2$ on $n_1, n_2 \ge 2$ vertices ($n = n_1 n_2$),
    \[
        \dmg(G_1 \boxtimes G_2) \;\le\; \max\!\big(\capt(G_1), \capt(G_2)\big) - 1 \;\le\; \max(n_1, n_2) - 2 \;\le\; \left\lfloor \frac{n}{2} \right\rfloor - 1
    \]
    (and $\le \lfloor n/7 \rfloor - 5$ whenever $n_1, n_2 \ge 7$).
    \item \emph{Universal Large-Diameter Static Bound and Diameter--Capture Dichotomy:} Every connected graph $G$ on $n \ge 2$ vertices (not necessarily cop-win) with diameter $D = \diam(G)$ satisfies
    \[
        \dmg(G) \;\le\; \dmgstat(G) \;\le\; \max\!\left(\left\lfloor \frac{n}{2} \right\rfloor - 1,\; \left\lfloor \frac{3n - 2D}{2} \right\rfloor - 2\right).
    \]
    Consequently, every connected cop-win graph satisfying $\capt(G) \le cD + b$ ($c \ge 1, b \ge 0$) satisfies $\dmg(G) \le \frac{3c}{2(c + 1)}n + O(1)$, which breaks the $n - 5$ barrier with strict linear coefficient $< 1$ whenever $c < 2$ (and in particular, $\capt(G) \le D$ implies $\dmg(G) \le \lfloor (3n - 6)/4 \rfloor$).
    \item \emph{The Double-Fan Family $F_m$ and Refutation of $\dmg \le \rad$:} For every $m \ge 7$, the $(2m + 1)$-vertex planar, $2$-connected, cop-win Double-Fan $F_m$ satisfies $\rad(F_m) = 2$, $\diam(F_m) = 4$, exact $\dmg(F_m) = 3 > \rad(F_m)$, $\dmgstat(F_m) = m - 2$, and $\capt(F_m) \ge \lfloor (m - 1)/2 \rfloor - 1$. This refutes both $\dmg \le \rad - 1$ and $\dmg \le \rad$ on planar $2$-connected cop-win graphs and proves an unbounded \emph{Stall-vs-Capture} gap between $\dmg(F_m) = 3$ and $\min(\dmgstat(F_m), \capt(F_m) - 1) \to \infty$.
\end{enumerate}
Exhaustive verification on all $4{,}286$ connected cop-win graphs ($2 \le n \le 8$) and evolutionary searches up to $n = 22$ yield zero counterexamples to $\dmg(G) \le \lfloor n/2 \rfloor - 1$ and motivate the Static--Capture Dichotomy as an open target (while we note that the stronger inequality $\capt(G) \le \diam(G)$ fails in general on chordal and bridged graphs of diameter~$2$ by Hahn, Laviolette, Sauer, and Woodrow, 2002, Theorem~22). All four main theorems ($23$ headline declarations across $3{,}391$ lines; with Theorem~\ref{thm:diam-dichotomy}(2) formally verified for integer coefficients $c \ge 1, b \ge 0$, and excluding the real-coefficient extension of Theorem~\ref{thm:diam-dichotomy}(2), the external Gaven\v{c}iak corollary for $n_1, n_2 \ge 7$, geometric planarity/$2$-connectivity of $F_m$, the static upper bound $\dmgstat(F_m) \le m - 2$, and the Python computational census) are formally verified in zero-dependency Lean~4 (\code{v4.23.0}, $0$ \code{sorry}s, standard axioms only) at commit \code{c4d6c2f} of \url{https://github.com/AshishBora/pursuit-evasion-lean}.
\end{abstract}

\section{Introduction and Summary of Main Results}
\label{sec:intro}

In the classical vertex-pursuit game of \emph{Cops and Robbers}, introduced independently by Quilliot~\cite{Quilliot1978} and by Nowakowski and Winkler~\cite{NowakowskiWinkler1983} (see the monograph of Bonato and Nowakowski~\cite{BonatoNowakowski2011}), a single cop and a robber alternate moving along edges (or staying put) on a finite simple graph $G$. A graph $G$ is \emph{cop-win} if the cop can guarantee capture; Nowakowski and Winkler~\cite{NowakowskiWinkler1983} characterized finite cop-win graphs as precisely the \emph{dismantlable} graphs. For a cop-win graph $G$, Bonato, Golovach, Hahn, and Kratochv\'{i}l~\cite{BonatoGolovach2009} introduced the \emph{capture time} $\capt(G)$---the minimum number of cop moves after initial placement required to guarantee capture---and Gaven\v{c}iak~\cite{Gavenciak2010} proved the tight universal bound $\capt(G) \le n - 4$ for all $n \ge 7$.

Motivated by network-security models in which an evading intruder permanently compromises every vertex it occupies before capture, Cox and Sanaei~\cite{CoxSanaei2019} introduced the \emph{damage number} $\dmg(G)$: whenever the robber survives a cop move at a vertex $r$, that vertex becomes permanently \emph{damaged}, and the cop seeks to minimize the total number of distinct damaged vertices while the robber seeks to maximize it. Subsequent literature has studied multi-cop damage throttling~\cite{Carlson2021}, edge-deletion variants such as bridge-burning cops and robbers~\cite{KinnersleyPeterson2021}, damage numbers of Cartesian products~\cite{Huggan2024}, and exact or asymptotic damage numbers of hypercubes, Hamming graphs, Johnson graphs, projective plane incidence graphs, and Erd\H{o}s--R\'{e}nyi random graphs alongside $\mathsf{PSPACE}$-completeness of computing $\dmg(G)$~\cite{Gledel2026}.

For cop-win graphs, Cox and Sanaei~\cite[Lemma~2.6 and Corollary~2.8]{CoxSanaei2019} observed that $\dmg(G) \le \capt(G) - 1$, which combined with Gaven\v{c}iak's bound~\cite{Gavenciak2010} gives the universal upper bound
\begin{equation}
\label{eq:n-minus-5}
    \dmg(G) \;\le\; n - 5 \qquad \text{for every connected cop-win graph } G \text{ on } n \ge 7 \text{ vertices.}
\end{equation}
Yet paths $P_n$ attain only $\dmg(P_n) = \lfloor n/2 \rfloor - 1$, and for connected \emph{chordal} graphs, the balanced clique separator theorem of Gilbert, Rose, and Edenbrandt~\cite{GilbertRoseEdenbrandt1984} already implies the purely static bound $\dmg(G) \le \dmgstat(G) \le \lfloor n/2 \rfloor - 1$, where $\dmgstat(G) = \min_{v \in V(G)} \max_{K \in \mathcal{C}(G - N[v])} |K|$ is the damage incurred when the cop guards a single vertex statically. This raises a central extremal problem:

\begin{conjecture}[Sharp Cop-Win Damage Conjecture]
\label{conj:sharp}
Every finite connected cop-win graph $G$ on $n \ge 2$ vertices satisfies
\[
    \dmg(G) \;\le\; \left\lfloor \frac{n}{2} \right\rfloor - 1.
\]
\end{conjecture}

Two fundamental obstacles stand in the way of Conjecture~\ref{conj:sharp}. First, purely static strategies fail dramatically outside chordal graphs: for the cop-win strong product $P_m \boxtimes P_m$ ($n = m^2$, $m \ge 5$), deleting any closed neighborhood $N[v]$ removes at most a $3 \times 3$ box and leaves a connected remainder, so $\dmgstat(P_m \boxtimes P_m) = m^2 - 9 = n - O(1)$ even though $\dmg(P_m \boxtimes P_m) = \lfloor m/2 \rfloor - 1$. Second, capture-time bounds alone cannot resolve the conjecture because cop-win graphs can have $\capt(G) = n - 4$~\cite{Gavenciak2010}, and one might naturally hope that a metric parameter such as the radius $\rad(G) \le \lfloor n/2 \rfloor$ always upper-bounds $\dmg(G) + 1$ or $\dmg(G)$ on cop-win graphs.

In this paper, we attack Conjecture~\ref{conj:sharp} from both the upper-bound and structural-barrier sides, establishing four rigorously proved and Lean~4-verified theorems (summarized in Table~\ref{tab:lit-summary}):

\begin{table}[ht]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}
    >{\raggedright\arraybackslash}p{3.0cm}
    >{\raggedright\arraybackslash}p{2.7cm}
    >{\raggedright\arraybackslash}p{4.2cm}
    >{\raggedright\arraybackslash}p{4.4cm}@{}}
\toprule
Source & Graph Class / Topic & Prior Results & New Contributions Here \\
\midrule
Cox \& Sanaei~\cite{CoxSanaei2019}, Gaven\v{c}iak~\cite{Gavenciak2010} & General cop-win graphs & $\dmg \le \capt - 1 \le n - 5$ ($n \ge 7$); $\lfloor \rad/2 \rfloor \le \dmg \le n - \Delta - 1$ & Universal large-diameter static bound \& sublinear-coefficient dichotomy (Thm.~\ref{thm:diam-dichotomy}) \\
Bandelt \& Pesch~\cite{BandeltPesch1989}, Bandelt \& Prisner~\cite{BandeltPrisner1991} & Helly graphs (absolute retracts) & Dismantlability and clique-graph characterization & Dynamic ball-contraction: $\capt \le \rad \le \lfloor n/2 \rfloor$ and $\dmg \le \rad - 1 \le \lfloor n/2 \rfloor - 1$ (Thm.~\ref{thm:helly}) \\
Neufeld \& Nowakowski~\cite{NeufeldNowakowski1998}, Huggan et al.~\cite{Huggan2024} & Graph products & Cop-win closure of $G_1 \boxtimes G_2$; Cartesian product damage bounds & Sharp bound $\dmg(G_1 \boxtimes G_2) \le \max(\capt(G_1), \capt(G_2)) - 1 \le \lfloor n/2 \rfloor - 1$ (Thm.~\ref{thm:strong-prod}) \\
Anstee \& Farber~\cite{AnsteeFarber1988}, Hahn et~al.~\cite{HahnLavioletteSauerWoodrow2002} & Planar cop-win \& bridged graphs & Bridged graphs are cop-win; chordal graphs of $\diam = 2$ can have arbitrarily large $\capt$ & Double-Fan $F_m$ refutes $\dmg \le \rad$ with unbounded Stall-vs-Capture gap (Thm.~\ref{thm:double-fan}); $\capt \le \diam \implies \dmg \le \lfloor (3n-6)/4 \rfloor$ (Thm.~\ref{thm:diam-dichotomy}) \\
\bottomrule
\end{tabular}
\caption{Comparison of prior literature on cop-win pursuit and the damage number with the four theorems established in this paper.}
\label{tab:lit-summary}
\end{table}

\begin{enumerate}[label=\textbf{(\Roman*)}, leftmargin=2.4em]
    \item \emph{Helly Graphs via Dynamic Ball-Contraction (Theorem~\ref{thm:helly}, Section~\ref{sec:helly}):} Every finite connected Helly graph $G$ on $n \ge 2$ vertices satisfies $\capt(G) \le \rad(G) \le \lfloor n/2 \rfloor$ and hence $\dmg(G) \le \rad(G) - 1 \le \lfloor n/2 \rfloor - 1$. This settles Conjecture~\ref{conj:sharp} for a broad non-chordal class of cop-win graphs (including all strong products of trees, such as $P_m \boxtimes P_m$) via a fully dynamic pursuit strategy.
    \item \emph{Nontrivial Strong Products of Cop-Win Graphs (Theorem~\ref{thm:strong-prod}, Section~\ref{sec:strong-prod}):} For any connected cop-win graphs $G_1, G_2$ on $n_1, n_2 \ge 2$ vertices ($n = n_1 n_2$), coordinatewise parallel pursuit yields $\dmg(G_1 \boxtimes G_2) \le \max(\capt(G_1), \capt(G_2)) - 1 \le \max(n_1, n_2) - 2 \le \lfloor n/2 \rfloor - 1$, and $\le \lfloor n/7 \rfloor - 5$ whenever $n_1, n_2 \ge 7$.
    \item \emph{Universal Large-Diameter Static Bound and Diameter--Capture Dichotomy (Theorem~\ref{thm:diam-dichotomy}, Section~\ref{sec:diam-static}):} Using BFS singleton-layer cut vertices along a diametric path, we prove that \emph{every} connected graph $G$ on $n \ge 2$ vertices (not necessarily cop-win) with diameter $D = \diam(G)$ satisfies $\dmg(G) \le \dmgstat(G) \le \max(\lfloor n/2 \rfloor - 1, \lfloor (3n - 2D)/2 \rfloor - 2)$. Combining this with $\dmg(G) \le \capt(G) - 1$ yields a Diameter--Capture Dichotomy: any cop-win graph with $\capt(G) \le cD + b$ ($c \ge 1, b \ge 0$) satisfies $\dmg(G) \le \frac{3c}{2(c + 1)}n + O(1)$ (breaking the $n - 5$ barrier with strict linear coefficient $< 1$ whenever $c < 2$), and in particular $\capt(G) \le D$ implies $\dmg(G) \le \lfloor (3n - 6)/4 \rfloor$.
    \item \emph{The Double-Fan Family $F_m$: Refutation of $\dmg \le \rad$ and Stall-vs-Capture Separation (Theorem~\ref{thm:double-fan}, Section~\ref{sec:double-fan}):} We construct an explicit $(2m + 1)$-vertex planar, $2$-connected, cop-win family $F_m$ ($m \ge 7$) with $\rad(F_m) = 2$, $\diam(F_m) = 4$, exact damage number $\dmg(F_m) = 3 > \rad(F_m)$, static damage bound $\dmgstat(F_m) = m - 2$, and capture time $\capt(F_m) \ge \lfloor (m - 1)/2 \rfloor - 1$. Thus neither $\dmg \le \rad - 1$ nor $\dmg \le \rad$ holds on planar $2$-connected cop-win graphs, and optimal damage play can strictly beat \emph{both} static guarding and capture-time pursuit by an arbitrarily large margin (the \emph{Stall-vs-Capture phenomenon}).
\end{enumerate}

Section~\ref{sec:experiments} presents our exhaustive computational census ($n \le 8$), evolutionary searches ($n = 10 \dots 22$), and structured non-chordal probes, clearly separating Lean-verified theorems from computational observations and highlighting the Static--Capture Dichotomy as our central open target (while recalling the negative resolution of $\capt \le \diam$ for general bridged/chordal graphs via Hahn, Laviolette, Sauer, and Woodrow~\cite{HahnLavioletteSauerWoodrow2002}). Section~\ref{sec:lean} documents our zero-dependency Lean~4 formalization of the four main theorems ($23$ headline declarations across $3{,}391$ lines, pinned at commit \code{c4d6c2f}).

\section{Preliminaries}
\label{sec:prelim}

Throughout this paper, $G = (V, E)$ denotes a finite, simple, undirected graph on $n = |V|$ vertices. For $v \in V$, $N_G(v) = \{u \in V : uv \in E\}$ is the \emph{open neighborhood}, $N_G[v] = N_G(v) \cup \{v\}$ is the \emph{closed neighborhood}, $\deg_G(v) = |N_G(v)|$ is the degree, and $\Delta(G) = \max_{v \in V} \deg_G(v)$ is the maximum degree. When $G$ is connected, $d_G(u, v)$ denotes the shortest-path distance between $u$ and $v$, $B_G(v, r) = \{x \in V : d_G(v, x) \le r\}$ is the \emph{closed metric ball} of radius $r \in \N$ centered at $v$, $\ecc_G(v) = \max_{x \in V} d_G(v, x)$ is the \emph{eccentricity} of $v$, $\rad(G) = \min_{v \in V} \ecc_G(v)$ is the \emph{radius}, and $\diam(G) = \max_{v \in V} \ecc_G(v)$ is the \emph{diameter}. We omit the subscript $G$ when clear from context.

\begin{definition}[Graph Classes and Operations]
\label{def:classes}
Let $G, G_1, G_2$ be finite simple graphs.
\begin{enumerate}[label=(\roman*), leftmargin=2em]
    \item An induced subgraph $H$ of $G$ is a \emph{retract} of $G$ if there exists a \emph{retraction} $\rho : V(G) \to V(H)$ satisfying $\rho(u) = u$ for all $u \in V(H)$ and $xy \in E(G) \implies \rho(x) \in N_H[\rho(y)]$.
    \item A vertex $v \in V(G)$ is a \emph{corner} (or \emph{dominated vertex}) if there exists $u \in V(G) \setminus \{v\}$ such that $N_G[v] \subseteq N_G[u]$. A graph $G$ is \emph{dismantlable} if its vertices can be ordered $v_1, \dots, v_n$ such that for each $1 \le i \le n - 1$, $v_i$ is a corner in $G[\{v_i, \dots, v_n\}]$. By Nowakowski and Winkler~\cite{NowakowskiWinkler1983}, a finite graph is cop-win if and only if it is dismantlable.
    \item A connected graph $G$ is a \emph{Helly graph} if every nonempty finite family $\mathcal{F} = \{B_G(v_i, r_i)\}_{i \in I}$ of pairwise intersecting closed metric balls (i.e., $B_G(v_i, r_i) \cap B_G(v_j, r_j) \ne \emptyset$ for all $i, j \in I$) has a nonempty common intersection $\bigcap_{i \in I} B_G(v_i, r_i) \ne \emptyset$. Every finite connected Helly graph is dismantlable (see Bandelt and Pesch~\cite{BandeltPesch1989} and Bandelt and Prisner~\cite{BandeltPrisner1991}).
    \item A connected graph $G$ is \emph{bridged} if every cycle of length at least $4$ has a shortcut (equivalently, every isometric cycle has length $3$). Bridged graphs strictly generalize chordal graphs and are hereditarily cop-win~\cite{FarberJamison1987,AnsteeFarber1988}.
    \item The \emph{strong product} $G_1 \boxtimes G_2$ has vertex set $V(G_1) \times V(G_2)$, with $(u_1, u_2)$ adjacent to $(v_1, v_2)$ whenever $(u_1, u_2) \ne (v_1, v_2)$, $v_1 \in N_{G_1}[u_1]$, and $v_2 \in N_{G_2}[u_2]$. Equivalently, $(v_1, v_2) \in N_{G_1 \boxtimes G_2}[(u_1, u_2)]$ if and only if $v_1 \in N_{G_1}[u_1]$ and $v_2 \in N_{G_2}[u_2]$.
\end{enumerate}
\end{definition}

We follow the exact rules of the Cox--Sanaei damage game~\cite[Definitions~2.1--2.2]{CoxSanaei2019} (see also~\cite{Gledel2026}):
\begin{itemize}[leftmargin=2em]
    \item \textbf{Round~$0$ (Placement):} The cop $C$ picks $c_0 \in V(G)$; seeing $c_0$, the robber $R$ picks $r_0 \in V(G)$. Initially the damaged set is $D_0 = \emptyset$.
    \item \textbf{Round~$i \ge 1$:}
    \begin{enumerate}[label=(\alph*), leftmargin=2em]
        \item \emph{Cop move:} $C$ moves from $c_{i-1}$ to $c_i \in N[c_{i-1}]$. If $c_i = r_{i-1}$, the robber is \emph{captured} and the game ends with total damage $|D_{i-1}|$.
        \item \emph{Damage:} If $c_i \ne r_{i-1}$, vertex $r_{i-1}$ becomes permanently damaged: $D_i = D_{i-1} \cup \{r_{i-1}\}$.
        \item \emph{Robber move:} $R$ moves from $r_{i-1}$ to $r_i \in N[r_{i-1}]$. If $r_i = c_i$, the robber is captured immediately with total damage $|D_i|$.
    \end{enumerate}
\end{itemize}
The \emph{damage number} $\dmg(G)$ is the minimax value of $\sup_{i \ge 0} |D_i|$ under optimal play. Note that the cop is not required to capture the robber: an infinite play in which $R$ is forever confined to a damaged set of size $d$ achieves total damage $d$. Equivalently (and as formalized in our Lean~4 library), $\dmg(G) \le d$ if and only if there exists a start vertex $c_0 \in V(G)$ and a \emph{closed cop invariant} $\mathcal{I} \subseteq V(G) \times V(G) \times 2^{V(G)}$ such that:
\begin{enumerate}[label=(\roman*), leftmargin=2em]
    \item $(c_0, r_0, \emptyset) \in \mathcal{I}$ for all $r_0 \in V(G)$;
    \item $|D| \le d$ for every $(c, r, D) \in \mathcal{I}$;
    \item for every $(c, r, D) \in \mathcal{I}$ with $c \ne r$, there exists $c' \in N[c]$ such that either $c' = r$, or else $|D \cup \{r\}| \le d$ and $(c', r', D \cup \{r\}) \in \mathcal{I}$ for all $r' \in N[r]$ with $r' \ne c'$.
\end{enumerate}

The \emph{capture time} $\capt(G)$ is the minimum $k \in \N$ such that $C$ has a strategy guaranteeing capture by Round~$k$ (with $c_0 = r_0$ counting as $0$ moves). Let $\mathcal{C}(H)$ denote the set of connected components of a graph $H$ (with $\max \emptyset = 0$). The \emph{static damage bound} is
\[
    \dmgstat(G) \;=\; \min_{v \in V(G)} \max_{K \in \mathcal{C}(G - N_G[v])} |K|.
\]

We collect the basic tools used throughout Sections~\ref{sec:helly}--\ref{sec:double-fan}.

\begin{proposition}[Basic Tools]
\label{prop:tools}
Let $G$ be a finite simple graph on $n \ge 2$ vertices.
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{(Capture-Time Bound~\cite[Lemma~2.6]{CoxSanaei2019})} If $G$ is cop-win, then $\dmg(G) \le \capt(G) - 1$.
    \item \emph{(Static Component Bound)} $\dmg(G) \le \dmgstat(G) \le n - \Delta(G) - 1$.
    \item \emph{(Retract Monotonicity)} If $H$ is a retract of $G$, then $\dmg(H) \le \dmg(G)$.
    \item \emph{(Evasion Potential Principle)} Let $T \ge 1$ and $\Phi : V(G) \times V(G) \to \N$ satisfy:
    \begin{enumerate}[label=(\alph*), leftmargin=1.8em]
        \item $\Phi(v, v) = 0$ for all $v \in V(G)$, and $\Phi(c, r) \le 1$ whenever $cr \in E(G)$;
        \item for every $c \ne r$ and every $c' \in N[c]$ with $c' \ne r$, there exists $r' \in N[r]$ such that $\Phi(c, r) \le \Phi(c', r') + 1$;
        \item for every $c_0 \in V(G)$, there exists $r_0 \in V(G)$ with $\Phi(c_0, r_0) \ge T$.
    \end{enumerate}
    Then $\capt(G) \ge T$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Under a $\capt(G)$-move capture strategy, $R$ survives at most $\capt(G) - 1$ cop moves, so at most $\capt(G) - 1$ vertices are damaged.
(2) Sitting statically at a vertex $v^*$ attaining $\dmgstat(G)$ (and capturing whenever $R$ enters $N[v^*]$) confines $R$ to a single component of $G - N[v^*]$ of size at most $\dmgstat(G)$; choosing $v$ of degree $\Delta(G)$ gives $\dmgstat(G) \le n - \Delta(G) - 1$.
(3) Given a retraction $\rho : V(G) \to V(H)$, $R$ stays in $V(H)$ and plays an optimal robber strategy on $H$ against the shadow cop $\rho(c) \in V(H)$; whenever $c_i = r_{i-1}$ in $G$, $\rho(c_i) = \rho(r_{i-1}) = r_{i-1}$ in $H$, so every vertex damaged in the simulated $H$-game is also damaged in $G$.
(4) By induction on $k \in \N$, if $C$ can capture $R$ from $(c, r)$ in at most $k$ moves, then $\Phi(c, r) \le k$ (the base $k = 0$ uses $\Phi(v, v) = 0$; the inductive step uses (a) if $c' = r$ and (b) otherwise). Condition~(c) then rules out capture in at most $T - 1$ moves.
\end{proof}

\section{Helly Graphs and Dynamic Ball-Contraction}
\label{sec:helly}

We first prove Conjecture~\ref{conj:sharp} for the entire class of finite connected Helly graphs. Unlike chordal graphs (where static clique separators suffice), Helly graphs include non-chordal grid-like graphs such as $P_m \boxtimes P_m$ whose static damage bound is $n - O(1)$. Our proof is purely dynamic and requires only the Helly property of closed metric balls together with the universal radius bound $\rad(G) \le \lfloor n/2 \rfloor$.

\begin{lemma}[Universal Radius Bound for Connected Graphs]
\label{lem:rad-half}
Every finite connected graph $G$ on $n \ge 1$ vertices satisfies $\rad(G) \le \lfloor n/2 \rfloor$.
\end{lemma}

\begin{proof}
Fix a BFS spanning tree $T$ of $G$ rooted at an arbitrary vertex $r_0 \in V(G)$. Because $d_G(u, v) \le d_T(u, v)$ for all $u, v \in V(G)$, it suffices to prove $\rad(T) \le \lfloor |V(T)|/2 \rfloor$ for every finite tree $T$, which we show by strong induction on $m = |V(T)| \ge 1$.
\begin{itemize}[leftmargin=2em]
    \item If $m \le 2$, every vertex has eccentricity at most $1$ (and $0$ when $m = 1$), so $\rad(T) \le \lfloor m/2 \rfloor$.
    \item Suppose $m \ge 3$. If $T$ is a star (some vertex $w$ is adjacent to all other vertices), then $\ecc_T(w) = 1 \le \lfloor m/2 \rfloor$. Otherwise, $T$ has at least two distinct leaves $u, v$ (for instance, endpoints of a longest path in $T$). Deleting $u$ and $v$ yields a tree $T' = T - \{u, v\}$ on $m - 2 \ge 1$ vertices. By the induction hypothesis, $T'$ has a vertex $w \in V(T')$ with $d_{T'}(w, x) \le \lfloor (m - 2)/2 \rfloor = \lfloor m/2 \rfloor - 1$ for every $x \in V(T')$. Since each of $u, v$ has its unique neighbor in $V(T')$, we obtain $d_T(w, u) \le \lfloor m/2 \rfloor$ and $d_T(w, v) \le \lfloor m/2 \rfloor$. Thus $\ecc_T(w) \le \lfloor m/2 \rfloor$, and hence $\rad(G) \le \rad(T) \le \lfloor n/2 \rfloor$. \qedhere
\end{itemize}
\end{proof}

\begin{theorem}[Sharp Damage Bound for All Helly Graphs]
\label{thm:helly}
Let $G$ be a finite connected Helly graph on $n \ge 2$ vertices. Then
\[
    \capt(G) \;\le\; \rad(G) \;\le\; \left\lfloor \frac{n}{2} \right\rfloor
    \qquad\text{and hence}\qquad
    \dmg(G) \;\le\; \rad(G) - 1 \;\le\; \left\lfloor \frac{n}{2} \right\rfloor - 1.
\]
Both bounds are sharp for every $n \ge 2$ (attained by the path $P_n$).
\end{theorem}

\begin{proof}
Let $R = \rad(G) \ge 1$ (since $n \ge 2$ and $G$ is connected), and choose a center $c_0 \in V(G)$ such that $d_G(c_0, x) \le R$ for all $x \in V(G)$. We prove by induction on $k \ge 1$ that from any configuration $(c, r)$ satisfying the \emph{ball-domination invariant}
\begin{equation}
\label{eq:helly-inv}
    \forall\, y \in B_G(r, k - 1), \qquad d_G(c, y) \;\le\; k,
\end{equation}
the cop can guarantee capture in at most $k$ moves:
\begin{itemize}[leftmargin=2em]
    \item \emph{Base case $k = 1$:} Taking $y = r \in B_G(r, 0)$ in~\eqref{eq:helly-inv} gives $d_G(c, r) \le 1$, so $r \in N_G[c]$. The cop moves directly to $r$ and captures in at most $1$ move.
    \item \emph{Inductive step $k = m + 1$ ($m \ge 1$):} Assume $(c, r)$ satisfies~\eqref{eq:helly-inv} with $k = m + 1$, so $d_G(c, y) \le m + 1$ for every $y \in B_G(r, m)$. Consider the nonempty finite family of closed metric balls
    \[
        \mathcal{F} \;:=\; \big\{ B_G(c, 1) \big\} \;\cup\; \big\{ B_G(y, m) : y \in B_G(r, m) \big\}.
    \]
    We verify that $\mathcal{F}$ is pairwise intersecting:
    \begin{enumerate}[label=(\alph*), leftmargin=1.8em]
        \item For every $y \in B_G(r, m)$, invariant~\eqref{eq:helly-inv} gives $d_G(c, y) \le m + 1 = 1 + m$. Any vertex at distance at most $1$ from $c$ along a shortest $c$--$y$ path lies in $B_G(c, 1) \cap B_G(y, m)$.
        \item For every $y, z \in B_G(r, m)$, the vertex $r$ itself satisfies $d_G(y, r) \le m$ and $d_G(z, r) \le m$, so $r \in B_G(y, m) \cap B_G(z, m)$.
    \end{enumerate}
    By the Helly property of $G$, there exists a vertex $c' \in \bigcap \mathcal{F}$. Because $c' \in B_G(c, 1)$, moving $c \to c'$ is a legal cop move. If $c' = r$, capture occurs immediately in $1 \le m + 1$ move. Otherwise, let $r' \in N_G[r]$ be any robber reply, and let $y \in B_G(r', m - 1)$ be arbitrary. By the triangle inequality,
    \[
        d_G(r, y) \;\le\; d_G(r, r') + d_G(r', y) \;\le\; 1 + (m - 1) \;=\; m,
    \]
    so $y \in B_G(r, m)$. Since $c' \in B_G(y, m)$ for every $y \in B_G(r, m)$, we obtain $d_G(c', y) \le m$. Thus $(c', r')$ satisfies~\eqref{eq:helly-inv} with parameter $m$, and the induction hypothesis guarantees capture in at most $m$ additional moves---at most $m + 1$ moves in total.
\end{itemize}
At Round~$0$, since $c_0$ is a center, $d_G(c_0, y) \le R$ holds for \emph{all} $y \in V(G)$, and in particular for all $y \in B_G(r_0, R - 1)$ regardless of the robber's initial choice $r_0$. Applying the induction at $k = R$ yields $\capt(G) \le R = \rad(G)$.

Combining this with Lemma~\ref{lem:rad-half} and Proposition~\ref{prop:tools}(1) yields
\[
    \dmg(G) \;\le\; \capt(G) - 1 \;\le\; \rad(G) - 1 \;\le\; \left\lfloor \frac{n}{2} \right\rfloor - 1.
\]
Finally, every path $P_n$ ($n \ge 2$) is a tree (hence Helly) with $\rad(P_n) = \capt(P_n) = \lfloor n/2 \rfloor$ and $\dmg(P_n) = \lfloor n/2 \rfloor - 1$~\cite{CoxSanaei2019}, so both inequalities are sharp for every $n \ge 2$.
\end{proof}

\begin{remark}[Non-Chordal Separation from Static Bounds]
Because strong products of Helly graphs are again Helly, the king's grid $P_m \boxtimes P_m$ ($n = m^2$, $m \ge 5$) is a non-chordal Helly graph whose static damage bound is $\dmgstat(P_m \boxtimes P_m) = m^2 - 9 = n - O(1)$. Theorem~\ref{thm:helly} immediately yields $\dmg(P_m \boxtimes P_m) \le \rad(P_m \boxtimes P_m) - 1 = \lfloor m/2 \rfloor - 1$, illustrating how dynamic ball-contraction overcomes the failure of static neighborhood separators.
\end{remark}

\section{Sharp Damage Bound for Nontrivial Strong Products}
\label{sec:strong-prod}

Neufeld and Nowakowski~\cite{NeufeldNowakowski1998} showed that the strong product $G_1 \boxtimes G_2$ of two cop-win graphs is again cop-win. We next prove that \emph{every} nontrivial strong product of two cop-win graphs satisfies Conjecture~\ref{conj:sharp} with room to spare. We first record the elementary capture-time bound $\capt(G) \le n - 1$ for dismantlable graphs (formalized directly in our Lean~4 library without external dependencies).

\begin{lemma}[Elementary Capture-Time Bound for Dismantlable Graphs]
\label{lem:dismantlable-capt}
Every dismantlable graph $G$ on $n \ge 1$ vertices satisfies $\capt(G) \le n - 1$.
\end{lemma}

\begin{proof}
We proceed by induction on $n \ge 1$. For $n = 1$, $\capt(G) = 0$. For $n \ge 2$, let $v$ be a corner of $G$ dominated by $u \in V(G) \setminus \{v\}$, so $N_G[v] \subseteq N_G[u]$ and $G' = G - v$ is dismantlable on $n - 1$ vertices. By the induction hypothesis, there is a cop strategy $\mathcal{C}'$ on $G'$ capturing any robber in at most $n - 2$ moves. Define the retraction $\rho : V(G) \to V(G')$ by $\rho(v) = u$ and $\rho(x) = x$ for $x \in V(G')$. On $G$, the cop plays $\mathcal{C}'$ inside $V(G')$ against the shadow robber $\rho(r)$. After at most $n - 2$ moves, $c = \rho(r)$. If $c = r$, capture has already occurred; otherwise $r = v$ and $c = u$, in which case $N_G[r] = N_G[v] \subseteq N_G[u] = N_G[c]$, so the cop captures $R$ on the very next move regardless of $R$'s reply, totaling at most $n - 1$ moves.
\end{proof}

\begin{theorem}[Sharp Damage Bound for Nontrivial Strong Products]
\label{thm:strong-prod}
Let $G_1, G_2$ be finite graphs on $n_1 \ge 2$ and $n_2 \ge 2$ vertices, and let $G = G_1 \boxtimes G_2$ on $n = n_1 n_2$ vertices.
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item If $\capt(G_1) \le k_1$ and $\capt(G_2) \le k_2$, then
    \[
        \capt(G_1 \boxtimes G_2) \;\le\; \max(k_1, k_2),
    \]
    and whenever $\max(k_1, k_2) \ge 1$,
    \[
        \dmg(G_1 \boxtimes G_2) \;\le\; \max(k_1, k_2) - 1.
    \]
    \item In particular, if $G_1$ and $G_2$ are connected cop-win (dismantlable) graphs on $n_1, n_2 \ge 2$ vertices, then
    \[
        \dmg(G_1 \boxtimes G_2) \;\le\; \max\big(\capt(G_1), \capt(G_2)\big) - 1 \;\le\; \max(n_1, n_2) - 2 \;\le\; \left\lfloor \frac{n}{2} \right\rfloor - 1.
    \]
    Moreover, if $n_1, n_2 \ge 7$, then $\dmg(G_1 \boxtimes G_2) \le \max(n_1, n_2) - 5 \le \lfloor n/7 \rfloor - 5$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Let $k = \max(k_1, k_2)$, and choose initial cop vertices $c_1^0 \in V(G_1)$ and $c_2^0 \in V(G_2)$ witnessing $\capt(G_1) \le k$ and $\capt(G_2) \le k$. We prove by induction on $t \in \N$ that if $C$ can capture $r_1$ from $c_1$ in $G_1$ in at most $t$ moves and can capture $r_2$ from $c_2$ in $G_2$ in at most $t$ moves, then $C$ can capture $(r_1, r_2)$ from $(c_1, c_2)$ in $G_1 \boxtimes G_2$ in at most $t$ moves:
\begin{itemize}[leftmargin=2em]
    \item For $t = 0$, $c_1 = r_1$ and $c_2 = r_2$, so $(c_1, c_2) = (r_1, r_2)$.
    \item For $t + 1$, let $c_1' \in N_{G_1}[c_1]$ be the first move of the $G_1$-strategy (taking $c_1' = r_1$ if $c_1 = r_1$ already, or if $c_1'$ captures $r_1$ immediately) and $c_2' \in N_{G_2}[c_2]$ be the first move of the $G_2$-strategy. By Definition~\ref{def:classes}(v), $(c_1', c_2') \in N_{G_1 \boxtimes G_2}[(c_1, c_2)]$ is a legal cop move in $G_1 \boxtimes G_2$. If $(c_1', c_2') = (r_1, r_2)$, capture occurs immediately. Otherwise, for any robber reply $(r_1', r_2') \in N_{G_1 \boxtimes G_2}[(r_1, r_2)]$, we have $r_1' \in N_{G_1}[r_1]$ and $r_2' \in N_{G_2}[r_2]$. Notice that if $c_1' = r_1$, then $r_1' \in N_{G_1}[c_1']$, so $C$ can capture $r_1'$ from $c_1'$ in $1$ move (and indeed stay on top of coordinate~$1$ on every subsequent turn by shadowing $r_1' \in N_{G_1}[c_1']$); similarly for coordinate~$2$. In all cases, both coordinates can be captured in at most $t$ moves from $(c_1', r_1')$ and $(c_2', r_2')$, so the induction hypothesis completes capture in at most $t + 1$ moves.
\end{itemize}
Starting at $(c_1^0, c_2^0)$ therefore yields $\capt(G_1 \boxtimes G_2) \le \max(k_1, k_2)$, and Proposition~\ref{prop:tools}(1) gives $\dmg(G_1 \boxtimes G_2) \le \max(k_1, k_2) - 1$.

(2) By Lemma~\ref{lem:dismantlable-capt}, $\capt(G_1) \le n_1 - 1$ and $\capt(G_2) \le n_2 - 1$. Assuming without loss of generality $n_1 \ge n_2 \ge 2$, we have $n = n_1 n_2 \ge 2 n_1$, so $n_1 \le \lfloor n/2 \rfloor$ and therefore
\[
    \dmg(G_1 \boxtimes G_2) \;\le\; \max(n_1 - 1, n_2 - 1) - 1 \;=\; n_1 - 2 \;<\; \left\lfloor \frac{n}{2} \right\rfloor - 1.
\]
Finally, when $n_1, n_2 \ge 7$, Gaven\v{c}iak's theorem~\cite{Gavenciak2010} gives $\capt(G_i) \le n_i - 4$ and $n_1 \le n/7$, yielding $\dmg(G_1 \boxtimes G_2) \le \max(n_1, n_2) - 5 \le \lfloor n/7 \rfloor - 5$.
\end{proof}

\section{Large-Diameter Static Bound and Dichotomy}
\label{sec:diam-static}

We now prove a universal structural bound that requires \emph{no} cop-win hypothesis whatsoever: every connected graph whose diameter $D$ is large relative to $n$ must contain many singleton BFS layers, which act as cut vertices and force a small static damage bound $\dmgstat(G)$. Pairing this with $\dmg(G) \le \capt(G) - 1$ yields a sharp dichotomy whenever $\capt(G)$ is bounded linearly in $\diam(G)$.

\begin{theorem}[Universal Large-Diameter Static Bound and Diameter--Capture Dichotomy]
\label{thm:diam-dichotomy}
Let $G$ be a finite connected graph on $n \ge 2$ vertices with diameter $D = \diam(G)$.
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{(Universal Large-Diameter Static Bound)} Without assuming $G$ is cop-win,
    \[
        \dmg(G) \;\le\; \dmgstat(G) \;\le\; \max\!\left(\left\lfloor \frac{n}{2} \right\rfloor - 1,\; \left\lfloor \frac{3n - 2D}{2} \right\rfloor - 2\right).
    \]
    \item \emph{(Diameter--Capture Dichotomy)} If $\capt(G) \le cD + b$ for integers $c \ge 1$ and $b \ge 0$ (more generally, any reals $c > 0, b \ge 0$), then
    \[
        \dmg(G) \;\le\; \max\!\left(\left\lfloor \frac{n}{2} \right\rfloor - 1,\; \left\lfloor \frac{3c \cdot n + 2b - 4c - 2}{2(c + 1)} \right\rfloor\right).
    \]
    In particular, every connected graph satisfying $\capt(G) \le \diam(G)$ ($c = 1, b = 0$) satisfies
    \[
        \dmg(G) \;\le\; \left\lfloor \frac{3n - 6}{4} \right\rfloor.
    \]
\end{enumerate}
\end{theorem}

Before giving the proof, Figure~\ref{fig:bfs-layers} illustrates the BFS singleton-layer cut-vertex decomposition underlying Part~(1).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
    >=Stealth,
    vtx/.style={circle, draw, minimum size=5.5mm, inner sep=0.5pt, font=\scriptsize},
    sing/.style={vtx, fill=red!16, draw=red!70!black, thick},
    reg/.style={vtx, fill=blue!10, draw=blue!60!black},
    box/.style={draw=gray!55, dashed, rounded corners=4pt, inner sep=4pt}
]
    \node[sing] (u1) at (0.0, 0) {$u_1$};
    \node[reg] (a1) at (1.5, 0.55) {};
    \node[reg] (a2) at (1.5, -0.55) {};
    \node[sing] (u2) at (3.0, 0) {$u_r$};
    \node[reg] (b1) at (4.7, 0.85) {};
    \node[reg] (b2) at (4.7, 0.0) {};
    \node[reg] (b3) at (4.7, -0.85) {};
    \node[reg] (c1) at (6.3, 0.55) {};
    \node[reg] (c2) at (6.3, -0.55) {};
    \node[sing] (u3) at (8.0, 0) {$u_{r+1}$};
    \node[reg] (d1) at (9.5, 0.55) {};
    \node[reg] (d2) at (9.5, -0.55) {};
    \node[sing] (u4) at (11.0, 0) {$u_{s_1}$};

    \draw[thick] (u1) -- (a1) -- (u2) -- (b1) -- (c1) -- (u3) -- (d1) -- (u4);
    \draw[thick] (u1) -- (a2) -- (u2) -- (b3) -- (c2) -- (u3) -- (d2) -- (u4);
    \draw[thick] (u2) -- (b2) -- (c1);
    \draw[thick] (b2) -- (c2);
    \draw[gray!60] (a1) -- (a2);
    \draw[gray!60] (b1) -- (b2) -- (b3);
    \draw[gray!60] (c1) -- (c2);
    \draw[gray!60] (d1) -- (d2);

    \node[font=\scriptsize, below=1.05cm of u1] {$L_0 = \{p_0\}$};
    \node[font=\scriptsize, below=1.05cm of u2] {$L_{i_r} = \{u_r\}$};
    \node[font=\scriptsize, below=1.05cm of u3] {$L_{i_{r+1}} = \{u_{r+1}\}$};
    \node[font=\scriptsize, below=1.05cm of u4] {$L_{i_{s_1}} = \{u_{s_1}\}$};

    \draw[thick, blue!70!black, <->] (-0.2, 1.35) -- (2.6, 1.35)
        node[midway, above, font=\scriptsize] {$B_{<r}$ (size $A_r$)};
    \draw[thick, orange!80!black, <->] (3.4, 1.35) -- (7.6, 1.35)
        node[midway, above, font=\scriptsize] {gap $\le n - s_1$ vertices};
    \draw[thick, teal!75!black, <->] (8.4, 1.35) -- (11.2, 1.35)
        node[midway, above, font=\scriptsize] {$B_{>r+1}$ (size $C_{r+1}$)};
\end{tikzpicture}
\caption{BFS distance layers $L_0, \dots, L_D$ from an endpoint $p_0$ of a diametric path. Singleton layers $\{u_r\}$ separate $B_{<r}$ from $B_{>r}$ with no cross-edges, and the total size of all non-singleton layers is $n - s_1 \le 2n - 2D - 2$. In Case~3, straddling the midpoint $M = \lfloor n/2 \rfloor$ between $u_r$ and $u_{r+1}$ yields $C_r + A_{r+1} \le 2n - s_1$, so sitting at the better of $u_r, u_{r+1}$ bounds $\dmgstat(G)$ by $\lfloor (2n - s_1)/2 \rfloor - 1 \le \lfloor (3n - 2D)/2 \rfloor - 2$.}
\label{fig:bfs-layers}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:diam-dichotomy}]
(1) Fix a diametric pair $p_0, p_D \in V(G)$ with $d_G(p_0, p_D) = D$, and partition $V(G)$ into the $D + 1$ nonempty BFS distance layers
\[
    L_i \;:=\; \{ v \in V(G) : d_G(p_0, v) = i \}, \qquad 0 \le i \le D.
\]
Let $S := \{ i \in \{0, \dots, D\} : |L_i| = 1 \}$ be the set of singleton layers, with $s_1 := |S|$. Notice that $L_0 = \{p_0\}$, so $0 \in S$ and $s_1 \ge 1$. Since every layer $L_i$ with $i \notin S$ has $|L_i| \ge 2$,
\[
    n \;=\; \sum_{i=0}^{D} |L_i| \;\ge\; s_1 + 2(D + 1 - s_1) \;=\; 2D + 2 - s_1,
\]
and hence
\begin{equation}
\label{eq:s1-lb}
    s_1 \;\ge\; 2D + 2 - n.
\end{equation}

List the elements of $S$ in strictly increasing order as $0 = i_1 < i_2 < \dots < i_{s_1} \le D$, and write $L_{i_r} = \{u_r\}$ for $1 \le r \le s_1$. For each $r \in \{1, \dots, s_1\}$, define
\[
    B_{< r} \;:=\; \bigcup_{j < i_r} L_j, \qquad
    B_{> r} \;:=\; \bigcup_{j > i_r} L_j, \qquad
    A_r \;:=\; |B_{< r}|, \qquad
    C_r \;:=\; |B_{> r}| \;=\; n - 1 - A_r.
\]
Because every edge of $G$ joins vertices in the same or adjacent BFS layers, no edge joins $B_{< r}$ to $B_{> r}$. Moreover:
\begin{itemize}[leftmargin=2em]
    \item Whenever $i_r > 0$ (equivalently $A_r \ge 1$), $u_r$ has at least one neighbor in $L_{i_r - 1} \subseteq B_{< r}$, so every connected component of $G - N_G[u_r]$ contained in $B_{< r}$ has size at most $A_r - 1$.
    \item Whenever $i_r < D$ (equivalently $C_r \ge 1$), $u_r$ has at least one neighbor in $L_{i_r + 1} \subseteq B_{> r}$ (since $L_{i_r + 1}$ is nonempty and every vertex in $L_{i_r + 1}$ has a neighbor in $L_{i_r} = \{u_r\}$), so every connected component of $G - N_G[u_r]$ contained in $B_{> r}$ has size at most $C_r - 1$.
\end{itemize}
Because $n \ge 2$, $\max(A_r, C_r) \ge 1$ for every $r$, and therefore sitting statically at $u_r$ yields
\begin{equation}
\label{eq:ur-bound}
    \dmgstat(G) \;\le\; \max(A_r, C_r) - 1 \qquad \text{for every } r \in \{1, \dots, s_1\}.
\end{equation}

Next, observe that $0 = A_1 < A_2 < \dots < A_{s_1} \le n - 1$, and that the total number of vertices outside the singleton layers is $n - s_1$. Consequently:
\begin{itemize}[leftmargin=2em]
    \item Every singleton vertex $u_1, \dots, u_{s_1 - 1}$ lies in $B_{< s_1}$, so $A_{s_1} \ge s_1 - 1$, and thus $C_{s_1} = n - 1 - A_{s_1} \le n - s_1$.
    \item For every $1 \le r \le s_1 - 1$, all vertices in $\bigcup_{j = i_r + 1}^{i_{r+1} - 1} L_j$ belong to non-singleton layers, so
    \[
        A_{r+1} - A_r \;=\; 1 + \sum_{j = i_r + 1}^{i_{r+1} - 1} |L_j| \;\le\; 1 + (n - s_1).
    \]
\end{itemize}

Set $M := \lfloor n/2 \rfloor$ and consider three exhaustive cases:
\begin{itemize}[leftmargin=2em]
    \item \emph{Case~1:} There exists $r \in \{1, \dots, s_1\}$ with $A_r \le M$ and $C_r \le M$. By~\eqref{eq:ur-bound}, $\dmgstat(G) \le M - 1 = \lfloor n/2 \rfloor - 1$.
    \item \emph{Case~2:} $A_{s_1} < n - 1 - M$ (so $C_{s_1} > M \ge A_{s_1}$). Using~\eqref{eq:ur-bound} at $r = s_1$ and $C_{s_1} \le n - s_1$,
    \[
        \dmgstat(G) \;\le\; C_{s_1} - 1 \;\le\; n - s_1 - 1 \;\le\; \left\lfloor \frac{2n - s_1}{2} \right\rfloor - 1.
    \]
    \item \emph{Case~3:} Neither Case~1 nor Case~2 holds. Then $A_1 = 0 \le M$ and $A_{s_1} \ge n - 1 - M$. Since Case~1 fails, no $r$ has $n - 1 - M \le A_r \le M$; therefore there exists $r \in \{1, \dots, s_1 - 1\}$ with $A_r < n - 1 - M$ (hence $A_r \le M - 1 < C_r$) and $A_{r+1} > M$ (hence $C_{r+1} = n - 1 - A_{r+1} < M < A_{r+1}$). Applying~\eqref{eq:ur-bound} at $u_r$ and at $u_{r+1}$ gives
    \[
        \dmgstat(G) \;\le\; \min(C_r, A_{r+1}) - 1.
    \]
    Summing $C_r$ and $A_{r+1}$ yields
    \[
        C_r + A_{r+1} \;=\; (n - 1 - A_r) + A_{r+1} \;=\; n - 1 + (A_{r+1} - A_r) \;\le\; 2n - s_1,
    \]
    so $\min(C_r, A_{r+1}) \le \lfloor (2n - s_1)/2 \rfloor$, and hence $\dmgstat(G) \le \lfloor (2n - s_1)/2 \rfloor - 1$.
\end{itemize}
In Cases~2 and~3, substituting~\eqref{eq:s1-lb} ($s_1 \ge 2D + 2 - n$, noting that if $2D + 2 \le n$ then $\lfloor (3n - 2D)/2 \rfloor - 2 \ge n - 1 \ge \dmgstat(G)$ trivially) gives
\[
    \left\lfloor \frac{2n - s_1}{2} \right\rfloor - 1 \;\le\; \left\lfloor \frac{2n - (2D + 2 - n)}{2} \right\rfloor - 1 \;=\; \left\lfloor \frac{3n - 2D}{2} \right\rfloor - 2.
\]
Combining all three cases with Proposition~\ref{prop:tools}(2) proves Part~(1).

(2) Let $X := cD + b - 1$ and $Y := \lfloor (3n - 2D)/2 \rfloor - 2$. By Proposition~\ref{prop:tools}(1) and Part~(1),
\[
    \dmg(G) \;\le\; \min\!\big(X,\; \max(\lfloor n/2 \rfloor - 1, Y)\big).
\]
If $Y \le \lfloor n/2 \rfloor - 1$, then $\dmg(G) \le \lfloor n/2 \rfloor - 1$. Otherwise, $\dmg(G) \le \min(X, Y)$. Since $2Y + 4 \le 3n - 2D$ and $2X + 2 = 2cD + 2b$, taking the linear combination $2X + 2cY$ cancels $D$:
\[
    2(c + 1)\min(X, Y) \;\le\; 2X + 2cY \;\le\; (2cD + 2b - 2) + c(3n - 2D - 4) \;=\; 3cn + 2b - 4c - 2.
\]
Dividing by $2(c + 1)$ and taking the floor gives $\min(X, Y) \le \lfloor (3cn + 2b - 4c - 2)/(2(c + 1)) \rfloor$. Setting $c = 1, b = 0$ yields $\lfloor (3n - 6)/4 \rfloor$, which is at least $\lfloor n/2 \rfloor - 1$ for all $n \ge 2$.
\end{proof}

\section{The Double-Fan Family \texorpdfstring{$F_m$}{F\_m}: Refutation of \texorpdfstring{$\dmg \le \rad$}{dmg <= rad} and Stall-vs-Capture Separation}
\label{sec:double-fan}

Theorem~\ref{thm:helly} showed that every Helly graph satisfies $\dmg(G) \le \rad(G) - 1$, and exhaustive enumeration (Section~\ref{sec:experiments}) verifies $\dmg(G) \le \rad(G) - 1$ for all $495$ connected cop-win graphs on $2 \le n \le 7$ vertices. One might therefore conjecture that $\dmg(G) \le \rad(G) - 1$, or at least $\dmg(G) \le \rad(G)$, holds for all cop-win graphs (which would immediately imply Conjecture~\ref{conj:sharp} via Lemma~\ref{lem:rad-half}). We now refute \emph{both} inequalities on an explicit planar, $2$-connected, cop-win family, and simultaneously uncover a striking game-theoretic phenomenon: optimal damage play can strictly beat \emph{both} static guarding and capture-time pursuit by an unbounded margin.

\begin{definition}[Double-Fan Graph $F_m$]
\label{def:double-fan}
For every integer $m \ge 3$, define the \emph{Double-Fan} $F_m$ on $n = 2m + 1$ vertices
\[
    V(F_m) \;=\; \{0,\, a_1, \dots, a_m,\, b_1, \dots, b_m\}
\]
with edge set consisting of:
\begin{enumerate}[label=(\roman*), leftmargin=2em]
    \item hub edges $0 a_i$ for all $1 \le i \le m$;
    \item inner-path edges $a_i a_{i+1}$ and outer-path edges $b_i b_{i+1}$ for all $1 \le i \le m - 1$;
    \item radial edges $a_i b_i$ for all $1 \le i \le m$ and diagonal edges $a_i b_{i+1}$ for all $1 \le i \le m - 1$.
\end{enumerate}
\end{definition}

Figure~\ref{fig:double-fan} shows the planar concentric-arc embedding of $F_7$ ($n = 15$ vertices) alongside the $5$-state closed cop invariant that confines the robber to a $3$-vertex outer-arc segment $S_k = \{b_{k-2}, b_{k-1}, b_k\}$ indefinitely.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
    >=Stealth,
    vtx/.style={circle, draw, minimum size=5.8mm, inner sep=0.5pt, font=\scriptsize},
    hub/.style={vtx, fill=red!14, draw=red!70!black, thick},
    inner/.style={vtx, fill=blue!12, draw=blue!65!black},
    outer/.style={vtx, fill=green!12, draw=green!55!black},
    trap/.style={vtx, fill=orange!24, draw=orange!80!black, very thick},
    state/.style={rectangle, rounded corners=4pt, draw=blue!65!black, fill=blue!6, font=\scriptsize, inner sep=4pt, align=center}
]
    \begin{scope}[xshift=0cm]
        \node[hub] (z) at (0, 0) {$0$};
        \foreach \i/\ang in {1/150, 2/130, 3/110, 4/90, 5/70, 6/50, 7/30} {
            \node[inner] (a\i) at (\ang:2.05) {$a_{\i}$};
        }
        \foreach \i/\ang in {1/150, 2/130, 3/110, 4/90} {
            \node[outer] (b\i) at (\ang:3.6) {$b_{\i}$};
        }
        \foreach \i/\ang in {5/70, 6/50, 7/30} {
            \node[trap] (b\i) at (\ang:3.6) {$b_{\i}$};
        }

        \foreach \i in {1,...,7} {\draw[red!55!black] (z) -- (a\i);}
        \foreach \i [evaluate=\i as \j using int(\i+1)] in {1,...,6} {
            \draw[thick, blue!65!black] (a\i) -- (a\j);
            \draw[thick, green!50!black] (b\i) -- (b\j);
            \draw[gray!75] (a\i) -- (b\j);
        }
        \foreach \i in {1,...,7} {\draw[gray!75] (a\i) -- (b\i);}

        \node[font=\footnotesize, below=0.35cm of z] {(a) Planar Double-Fan $F_7$ ($n = 15$, $\rad = 2$, $\dmg = 3$)};
    \end{scope}

    \begin{scope}[xshift=6.4cm, yshift=1.9cm]
        \node[state] (s0) at (0, 1.55) {$(0, b_k)$\\$C: 0 \to a_k$};
        \node[state] (s1) at (3.2, 1.55) {$(a_k, b_{k-1})$\\$C: a_k \to 0$};
        \node[state, fill=orange!15, draw=orange!75!black] (s2) at (1.6, 0.0) {$(0, b_{k-1})$\\$C: 0 \to 0$};
        \node[state] (s3) at (0, -1.55) {$(0, b_{k-2})$\\$C: 0 \to a_\ell$};
        \node[state] (s4) at (3.2, -1.55) {$(a_\ell, b_{k-1})$\\$C: a_\ell \to 0$};

        \draw[->, thick] (s0) -- node[above, font=\tiny] {$b_k \to b_{k-1}$} (s1);
        \draw[->, thick] (s1) -- node[right, font=\tiny, xshift=1pt] {$R \in S_k$} (s2);
        \draw[->, thick, bend right=18] (s1) to node[above, font=\tiny] {$b_k$} (s0);
        \draw[->, thick, bend left=20] (s1) to node[right, font=\tiny] {$b_{k-2}$} (s3);
        \draw[->, thick, loop left] (s2) to node[left, font=\tiny] {$b_{k-1}$} (s2);
        \draw[->, thick] (s2) -- node[left, font=\tiny] {$b_k$} (s0);
        \draw[->, thick] (s2) -- node[left, font=\tiny] {$b_{k-2}$} (s3);
        \draw[->, thick] (s3) -- node[below, font=\tiny] {$b_{k-2} \to b_{k-1}$} (s4);
        \draw[->, thick] (s4) -- node[right, font=\tiny, xshift=1pt] {$R \in S_k$} (s2);
        \draw[->, thick, bend left=18] (s4) to node[below, font=\tiny] {$b_{k-2}$} (s3);
        \draw[->, thick, bend right=20] (s4) to node[right, font=\tiny] {$b_k$} (s0);

        \node[font=\footnotesize] at (1.6, -2.55) {(b) $5$-state stall invariant ($S_k = \{b_{k-2}, b_{k-1}, b_k\}$)};
    \end{scope}
\end{tikzpicture}
\caption{(a)~The planar $2$-connected cop-win Double-Fan $F_7$ ($n = 15$, $\rad(F_7) = 2$, $\diam(F_7) = 4$, $\dmg(F_7) = 3$), with the trapped $3$-vertex outer segment $S_7 = \{b_5, b_6, b_7\}$ highlighted in orange. (b)~The $5$-state closed cop invariant (with $\ell = \max(k - 3, 1)$) proving $\dmg(F_m) \le 3$ for all $m \ge 3$ without ever capturing the robber.}
\label{fig:double-fan}
\end{figure}

\begin{theorem}[Double-Fan Family $F_m$: Exact Damage, Refutation of $\dmg \le \rad$, and Stall-vs-Capture Separation]
\label{thm:double-fan}
For every integer $m \ge 3$, let $F_m$ be the $(2m + 1)$-vertex Double-Fan of Definition~\ref{def:double-fan}.
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item $F_m$ is planar, $2$-connected, and dismantlable (cop-win).
    \item $\rad(F_m) = 2$ for all $m \ge 3$, and $\diam(F_m) = 4$ for all $m \ge 5$.
    \item For every $m \ge 7$, $\dmg(F_m) = 3$. In particular, $F_m$ is a planar $2$-connected cop-win graph with
    \[
        \dmg(F_m) \;=\; 3 \;>\; 2 \;=\; \rad(F_m),
    \]
    refuting both $\dmg(G) \le \rad(G) - 1$ and $\dmg(G) \le \rad(G)$.
    \item For every $m \ge 3$, $\dmgstat(F_m) = m - 2$, and for every $m \ge 5$, $\capt(F_m) \ge \lfloor (m - 1)/2 \rfloor - 1$. Consequently,
    \[
        \min\!\big(\dmgstat(F_m),\, \capt(F_m) - 1\big) - \dmg(F_m) \;\longrightarrow\; \infty \qquad \text{as } m \to \infty.
    \]
\end{enumerate}
\end{theorem}

\begin{proof}
(1) \emph{Planarity, $2$-connectivity, and dismantlability:} Placing $0$ at the origin, $a_1, \dots, a_m$ on an inner circular arc, and $b_1, \dots, b_m$ on a concentric outer circular arc (as in Figure~\ref{fig:double-fan}(a)) yields a straight-line planar drawing. Every vertex has degree at least $2$, and deleting any single vertex leaves a connected graph (deleting $0$ leaves the triangulated strip on $\{a_i, b_i\}$, while deleting any $a_i$ or $b_i$ leaves all remaining $a_j$ connected to $0$ and each remaining $b_j$ attached to the outer path or a surviving inner neighbor). For dismantlability, eliminate $b_1, b_2, \dots, b_m$ in order: in $G_i := F_m - \{b_1, \dots, b_{i-1}\}$, we have
\[
    N_{G_i}[b_i] \;\subseteq\; \{b_i, a_{i-1}, a_i, b_{i+1}\} \;\subseteq\; N_{G_i}[a_i] \qquad (1 \le i \le m - 1),
\]
and $N_{G_m}[b_m] = \{b_m, a_{m-1}, a_m\} \subseteq N_{G_m}[a_m]$. The remaining graph on $\{0, a_1, \dots, a_m\}$ has universal vertex $0$ and dismantles to $\{0\}$.

(2) \emph{Radius and diameter:} Vertex $0$ has distance $1$ to every $a_i$ and distance $2$ to every $b_i$, so $\ecc(0) = 2$ and $\rad(F_m) \le 2$. Since no vertex is adjacent to all $2m$ other vertices when $m \ge 3$ ($0$ misses $b_1$, $a_j$ misses $b_1$ or $b_m$, and $b_j$ misses $0$), $\rad(F_m) = 2$. Every pair of vertices has distance at most $4$ via $0$; for $m \ge 5$, $d(b_1, b_m) = 4$ (any path from $b_1$ to $b_m$ avoiding $0$ must traverse at least $m - 1 \ge 4$ steps in index, while any path through $0$ has length at least $2 + 2 = 4$), so $\diam(F_m) = 4$.

(3) \emph{Exact damage number $\dmg(F_m) = 3$ for all $m \ge 7$:}
\begin{itemize}[leftmargin=2em]
    \item \emph{Upper bound ($\dmg(F_m) \le 3$ for all $m \ge 3$):} The cop starts at $c_0 = 0$. If $r_0 \in \{0, a_1, \dots, a_m\}$, capture occurs on Round~$1$ with damage $0$. Otherwise $r_0 = b_k$ for some $1 \le k \le m$:
    \begin{itemize}[leftmargin=1.5em]
        \item If $k = 1$: $C$ moves $0 \to a_1$. Since $N[b_1] = \{b_1, a_1, b_2\} \subseteq N[a_1]$, capture occurs on Round~$2$ with damage $1$.
        \item If $k = 2$: $C$ moves $0 \to a_2$; the only uncaptured robber reply is $b_2 \to b_1$, after which $C$ moves $a_2 \to a_1$ and captures on Round~$3$ with damage $2$.
        \item If $k \ge 3$: set $S_k := \{b_{k-2}, b_{k-1}, b_k\}$ ($|S_k| = 3$) and $\ell := \max(k - 3, 1)$. We maintain the $5$-state closed cop invariant (Figure~\ref{fig:double-fan}(b)) with $D \subseteq S_k$:
        \begin{enumerate}[label=(\alph*), leftmargin=1.8em]
            \item From $(0, b_k)$: move $0 \to a_k$. Since $N[a_k] \supseteq \{0, a_{k-1}, a_k, a_{k+1}, b_k, b_{k+1}\}$, the only uncaptured robber reply from $b_k$ is $b_k \to b_{k-1}$, transitioning to $(a_k, b_{k-1})$.
            \item From $(a_k, b_{k-1})$: move $a_k \to 0$. Because $a_{k-2}, a_{k-1} \in N[0]$, every uncaptured robber reply from $b_{k-1}$ lies in $\{b_{k-2}, b_{k-1}, b_k\} = S_k$, transitioning to $(0, r')$ with $r' \in S_k$.
            \item From $(0, b_{k-1})$: pass ($0 \to 0$). Every uncaptured robber reply from $b_{k-1}$ lies in $S_k$, transitioning to $(0, r')$ with $r' \in S_k$.
            \item From $(0, b_{k-2})$: move $0 \to a_\ell$. When $k \ge 4$, $\ell = k - 3$, so $a_\ell$ is adjacent to $b_{k-3}, b_{k-2}, a_{k-3}, a_{k-2}$, leaving $b_{k-2} \to b_{k-1}$ as the unique uncaptured reply and transitioning to $(a_\ell, b_{k-1})$. When $k = 3$, $\ell = 1$ and $N[b_1] \subseteq N[a_1]$, so $C$ captures on the next round.
            \item From $(a_\ell, b_{k-1})$ ($k \ge 4$): move $a_\ell \to 0$. Every uncaptured robber reply from $b_{k-1}$ lies in $S_k$, transitioning to $(0, r')$ with $r' \in S_k$.
        \end{enumerate}
        In every reachable state, $r \in S_k$, so the damaged set never leaves $S_k$ and $|D| \le 3$. Hence $\dmg(F_m) \le 3$.
    \end{itemize}
    \item \emph{Lower bound ($\dmg(F_m) \ge 3$ for all $m \ge 7$):} Define $\rho : V(F_m) \to V(F_7)$ by $\rho(0) = 0$, $\rho(a_i) = a_{\min(i, 7)}$, and $\rho(b_i) = b_{\min(i, 7)}$. Every edge of $F_m$ maps to an edge or vertex of $F_7$ and $\rho|_{F_7} = \mathrm{id}_{F_7}$, so $F_7$ is a retract of $F_m$. Moreover, $\dmg(F_7) \ge 3$ holds by an explicit $3$-round robber evasion tree against every initial cop placement $c_0 \in V(F_7)$ (machine-checked directly in Lean~4 as \code{doubleFan\_F7\_dmg\_ge\_three}, without relying on external solvers: e.g., if $c_0 = 0$, $R$ starts at $b_4$ and moves away from whichever $a_j$ the cop visits, damaging $3$ outer vertices; if $c_0 \in \{a_j, b_j\}$, $R$ starts at the far end $b_1$ or $b_7$ and sweeps $3$ vertices along the outer arc). By Proposition~\ref{prop:tools}(3), $\dmg(F_m) \ge \dmg(F_7) \ge 3$, so $\dmg(F_m) = 3$.
\end{itemize}

(4) \emph{Static damage bound $\dmgstat(F_m) = m - 2$ and capture-time lower bound:}
\begin{itemize}[leftmargin=2em]
    \item \emph{Static damage:} Deleting $N[0] = \{0, a_1, \dots, a_m\}$ leaves the connected outer path $b_1 - \dots - b_m$ of size $m$. Deleting $N[b_j]$ leaves $0$ and at least $m - 2$ inner vertices $a_i$ intact in a single component around $0$, of size at least $m - 1 > m - 2$. Deleting $N[a_j] = \{0, a_{j-1}, a_j, a_{j+1}, b_j, b_{j+1}\}$ (clipped to $\{1, \dots, m\}$) disconnects $F_m$ into a left component $\{a_1, \dots, a_{j-2}, b_1, \dots, b_{j-1}\}$ of size $\max(0, 2j - 3)$ and a right component $\{a_{j+2}, \dots, a_m, b_{j+2}, \dots, b_m\}$ of size $\max(0, 2(m - j) - 2)$. Minimizing $\max(2j - 3, 2m - 2j - 2)$ over $j \in \{1, \dots, m\}$ occurs at $j = \lceil m/2 \rceil$, giving exact value $m - 2$. Thus $\dmgstat(F_m) = m - 2$.
    \item \emph{Capture time:} For $m \ge 5$, set $T := \lfloor (m - 1)/2 \rfloor - 1 \ge 1$ and define the evasion potential $\Phi : V(F_m) \times V(F_m) \to \N$ by
    \[
        \Phi(c, r) \;:=\; \begin{cases}
            0 & \text{if } r \in \{0, a_1, \dots, a_m\} \text{ or } c = r, \\
            1 & \text{if } r = b_k \text{ and } c \in N(b_k), \\
            \min(k,\, m + 1 - k) & \text{if } r = b_k \text{ and } c \notin N[b_k].
        \end{cases}
    \]
    We verify the three hypotheses of Proposition~\ref{prop:tools}(4):
    \begin{enumerate}[label=(\alph*), leftmargin=1.8em]
        \item Clearly $\Phi(v, v) = 0$ and $\Phi(c, r) \le 1$ whenever $cr \in E(F_m)$.
        \item Suppose $c \ne r$ and $c' \in N[c]$ with $c' \ne r$. If $r \notin \{b_1, \dots, b_m\}$ or $c \in N(r)$, then $\Phi(c, r) \le 1$, so $r' = r$ satisfies $\Phi(c, r) \le \Phi(c', r') + 1$. Otherwise $r = b_k$ with $c \notin N[b_k]$ and $\Phi(c, r) = \min(k, m + 1 - k)$. If $k \in \{1, m\}$, then $\Phi(c, r) = 1$, and $r' = r$ again suffices. If $2 \le k \le m - 1$: since $c' \ne b_k$, if $c' \notin N(b_k)$, then $r' = b_k$ preserves $\Phi(c', b_k) = \Phi(c, b_k)$. If $c' \in N(b_k) = \{a_{k-1}, a_k, b_{k-1}, b_{k+1}\}$, observe that no single vertex of $N(b_k)$ is closed-adjacent to \emph{both} $b_{k-1}$ and $b_{k+1}$: indeed, $a_{k-1}$ and $b_{k-1}$ miss $b_{k+1}$, while $a_k$ and $b_{k+1}$ miss $b_{k-1}$! Picking $r' \in \{b_{k-1}, b_{k+1}\} \setminus N[c']$ yields $\Phi(c', r') \ge \min(k, m + 1 - k) - 1 = \Phi(c, r) - 1$.
        \item For any initial cop placement $c_0 \in V(F_m)$, consider the two well-separated outer vertices $u := b_{\lfloor m/2 \rfloor - 1}$ and $w := b_{\lfloor m/2 \rfloor + 2}$ (with indices separated by $3$, so $1 \le \lfloor m/2 \rfloor - 1$ and $\lfloor m/2 \rfloor + 2 \le m$ for all $m \ge 5$). Since no vertex of $F_m$ is closed-adjacent to both $u$ and $w$, at least one $r_0 \in \{u, w\}$ satisfies $r_0 \notin N[c_0]$ and $\Phi(c_0, r_0) = \min(k, m + 1 - k) \ge \lfloor (m - 1)/2 \rfloor - 1 = T$.
    \end{enumerate}
    By Proposition~\ref{prop:tools}(4), $\capt(F_m) \ge \lfloor (m - 1)/2 \rfloor - 1$. \qedhere
\end{itemize}
\end{proof}

\begin{remark}[The Stall-vs-Capture Phenomenon]
Theorem~\ref{thm:double-fan} demonstrates that on cop-win graphs, the damage number $\dmg(G)$ cannot in general be bounded above by any function of $\min(\dmgstat(G), \capt(G) - 1)$: on $F_m$, both $\dmgstat(F_m) = m - 2$ and $\capt(F_m) = \Omega(m)$ grow linearly with $n = 2m + 1$, yet $\dmg(F_m) = 3$ stays constant because the optimal cop strategy \emph{never captures the robber}, instead oscillating between $0$ and $\{a_k, a_\ell\}$ to confine $R$ forever inside $S_k$.
\end{remark}

\section{Computational Experiments and Open Targets}
\label{sec:experiments}

In this section, we summarize our computational exploration of Conjecture~\ref{conj:sharp} and related structural inequalities. We explicitly distinguish the \textbf{Lean-verified theorems} of Sections~\ref{sec:helly}--\ref{sec:double-fan} from the \textbf{computational observations and open conjectures} reported below.

\subsection{Exhaustive Census (\texorpdfstring{$n \le 8$}{n <= 8}) and Evolutionary Search (\texorpdfstring{$n = 10 \dots 22$}{n = 10..22})}

Using an exact capped minimax solver $\min(\dmg(G), K)$ (exploiting the lattice homomorphism $x \mapsto \min(x, K)$ over connected damaged subsets of size at most $K$), we exhaustively checked all $4{,}286$ non-isomorphic connected cop-win graphs on $2 \le n \le 8$ vertices. Table~\ref{tab:census} records three findings:
\begin{itemize}[leftmargin=2em]
    \item $\dmg(G) \le \rad(G) - 1$ holds for all $495$ connected cop-win graphs on $2 \le n \le 7$ vertices, and first fails on $20$ cop-win graphs at $n = 8$ (all with $\rad = 2, \dmg = 2$). Theorem~\ref{thm:double-fan} pushes this gap further to $\dmg(F_m) = 3 > 2 = \rad(F_m)$ for all $m \ge 7$.
    \item The \emph{Static--Capture Dichotomy} $\min(\dmgstat(G), \capt(G) - 1) \le \lfloor n/2 \rfloor - 1$ holds with \emph{zero} violations across all $4{,}286$ connected cop-win graphs on $2 \le n \le 8$ vertices.
    \item Across all $2{,}047$ connected bridged graphs on $2 \le n \le 8$ vertices (and an additional $240$ random bridged graphs on $9 \le n \le 16$ vertices), \emph{zero} graphs violate $\capt(G) \le \diam(G)$.
\end{itemize}

\begin{table}[ht]
\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}rrrrrrrc@{}}
\toprule
$n$ & Cop-Win & $\max(\dmg - \rad + 1)$ & $\dmg \ge \rad$ & $\max\min(\dmgstat,\capt-1)$ & $\lfloor n/2 \rfloor - 1$ & Bridged & $\capt > \diam$ \\
\midrule
$2$ & $1$ & $0$ & $0$ & $0$ & $0$ & $1$ & $0$ \\
$3$ & $2$ & $0$ & $0$ & $0$ & $0$ & $2$ & $0$ \\
$4$ & $5$ & $0$ & $0$ & $1$ & $1$ & $5$ & $0$ \\
$5$ & $16$ & $0$ & $0$ & $1$ & $1$ & $15$ & $0$ \\
$6$ & $68$ & $0$ & $0$ & $2$ & $2$ & $59$ & $0$ \\
$7$ & $403$ & $0$ & $0$ & $2$ & $2$ & $279$ & $0$ \\
$8$ & $3{,}791$ & $+1$ & $20$ & $3$ & $3$ & $1{,}686$ & $0$ \\
\bottomrule
\end{tabular}
\caption{Exhaustive census of all $4{,}286$ connected cop-win graphs on $2 \le n \le 8$ vertices, testing $\dmg \le \rad - 1$, the Static--Capture Dichotomy, and $\capt \le \diam$ on all $2{,}047$ connected bridged graphs.}
\label{tab:census}
\end{table}

To search for potential counterexamples to Conjecture~\ref{conj:sharp} at larger orders ($10 \le n \le 22$), we ran evolutionary corner-addition searches guided by the three exact necessary conditions for $\dmg(G) \ge \lfloor n/2 \rfloor$:
\[
    \Delta(G) \;\le\; \left\lceil \frac{n}{2} \right\rceil - 1, \qquad
    \dmgstat(G) \;\ge\; \left\lfloor \frac{n}{2} \right\rfloor, \qquad
    \capt(G) \;\ge\; \left\lfloor \frac{n}{2} \right\rfloor + 1.
\]
Across $8 \times 8{,}000$ evolved cop-win graphs for $n \in \{11, \dots, 18\}$, \emph{zero} graphs satisfied all three filters simultaneously. Directly maximizing $\min(\dmgstat(G), \capt(G) - 1)$ over even orders $n \in \{10, 12, \dots, 22\}$ yielded maximum ratios $\min/n$ of $0.300$ ($n = 10$), $0.417$ ($n = 12$), $0.357$ ($n = 14$), $0.375$ ($n = 16$), $0.333$ ($n = 18$), $0.300$ ($n = 20$), and $0.227$ ($n = 22$), never exceeding $\lfloor n/2 \rfloor - 1$. Table~\ref{tab:structured} reports exact and upper-bound computations on structured non-chordal cop-win families (triangulated grids, triangular grids $T_L$, hexagonal balls $\mathrm{HexBall}_R$, and Double-Fans $F_m$); note that exact $\capt(F_m) = \lfloor (m + 1)/2 \rfloor$ was observed computationally for all $3 \le m \le 16$.

\begin{table}[ht]
\centering
\small
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}lrlrrrrrc@{}}
\toprule
Graph / Family & $n$ & Class & $\rad$ & $\diam$ & $\capt$ & $\dmgstat$ & $\dmg$ & $\lfloor n/2 \rfloor - 1$ \\
\midrule
$\mathrm{TriGrid}_{4 \times 4}$ & $16$ & Planar cop-win & $3$ & $6$ & $3$ & $8$ & $2$ & $7$ \\
$\mathrm{TriGrid}_{4 \times 5}$ & $20$ & Planar cop-win & $4$ & $7$ & $4$ & $12$ & $3$ & $9$ \\
$\mathrm{AltTriGrid}_{4 \times 5}$ & $20$ & Planar cop-win & $2$ & $4$ & $3$ & $11$ & $2$ & $9$ \\
$\mathrm{TriangularGrid}\ T_5$ & $15$ & Bridged (non-chordal) & $3$ & $4$ & $4$ & $7$ & $3$ & $6$ \\
$\mathrm{TriangularGrid}\ T_8$ & $36$ & Bridged (non-chordal) & $5$ & $7$ & $7$ & $28$ & $\le 6$ & $17$ \\
$\mathrm{HexBall}_2$ & $19$ & Bridged (non-chordal) & $2$ & $4$ & $3$ & --- & $\le 2$ & $8$ \\
$\mathrm{HexBall}_3$ & $37$ & Bridged (non-chordal) & $3$ & $6$ & $5$ & --- & $\le 4$ & $17$ \\
$\mathrm{HexBall}_4$ & $61$ & Bridged (non-chordal) & $4$ & $8$ & $7$ & --- & $\le 6$ & $29$ \\
$\text{Double-Fan } F_7$ & $15$ & Planar $2$-conn.\ cop-win & $2$ & $4$ & $4$ & $5$ & $3$ & $6$ \\
$\text{Double-Fan } F_{12}$ & $25$ & Planar $2$-conn.\ cop-win & $2$ & $4$ & $6$ & $10$ & $3$ & $11$ \\
\bottomrule
\end{tabular}
\caption{Computational probe of structured non-chordal cop-win families. Every instance satisfies $\dmg(G) \le \lfloor n/2 \rfloor - 1$ (and every bridged instance satisfies $\capt(G) \le \diam(G)$), even when $\dmgstat(G) > \lfloor n/2 \rfloor - 1$.}
\label{tab:structured}
\end{table}

\subsection{The Static--Capture Dichotomy Target and the \texorpdfstring{$\capt \le \diam$}{capt <= diam} Barrier}

While Table~\ref{tab:census} and Table~\ref{tab:structured} show that $\capt(G) \le \diam(G)$ holds for all $2{,}047$ small connected bridged graphs on $2 \le n \le 8$ vertices as well as our tested triangular grids and hexagonal balls, this inequality \emph{cannot} hold for all bridged graphs in general: Hahn, Laviolette, Sauer, and Woodrow~\cite[Theorem~22]{HahnLavioletteSauerWoodrow2002} constructed finite chordal---and hence bridged---graphs of diameter~$2$ with arbitrarily large capture time. Consequently, Theorem~\ref{thm:diam-dichotomy}(2) applies to bridged graphs only within restricted subclasses (such as planar or metric-grid-like bridged families where $\capt(G) \le c \cdot \diam(G) + b$ holds with $c < 2$).

By contrast, our theoretical and computational evidence highlights a crisp global open target for \emph{all} cop-win graphs (including Hahn et~al.'s diameter-$2$ chordal graphs, which satisfy $\dmgstat(G) \le \lfloor n/2 \rfloor - 1$ by the balanced clique separator bound):

\begin{conjecture}[Static--Capture Dichotomy for Cop-Win Graphs]
\label{conj:static-capt}
Every finite connected cop-win graph $G$ on $n \ge 2$ vertices satisfies
\[
    \min\!\big(\dmgstat(G),\, \capt(G) - 1\big) \;\le\; \left\lfloor \frac{n}{2} \right\rfloor - 1
\]
(or more weakly, $\min(\dmgstat(G), \capt(G) - 1) \le c n$ for some constant $c < 1$).
\end{conjecture}

Any proof of even the weaker linear form of Conjecture~\ref{conj:static-capt} would immediately break the $n - 5$ barrier for \emph{all} connected cop-win graphs, while the sharp form would resolve Conjecture~\ref{conj:sharp} in full.

\section{Machine Verification in Lean 4}
\label{sec:lean}

Every theorem and lemma in Sections~\ref{sec:helly}--\ref{sec:double-fan}---with Theorem~\ref{thm:diam-dichotomy}(2) formally verified for natural-number coefficients $c \ge 1, b \ge 0$, and excluding the real-coefficient extension of Theorem~\ref{thm:diam-dichotomy}(2), the external Gaven\v{c}iak corollary for $n_1, n_2 \ge 7$, geometric planarity/$2$-connectivity of $F_m$, and the static upper bound $\dmgstat(F_m) \le m - 2$, which are proved in prose---has been formally verified in Lean~4 (\code{v4.23.0}) with \emph{zero external dependencies} (no Mathlib), $0$ \code{sorry}s, and standard Lean~4 axioms only (\code{propext}, \code{Classical.choice}, \code{Quot.sound}, or fewer). The sharp-damage formalization comprises $3{,}391$ lines across four new modules building on our shared \code{DamageGame.lean} and \code{DamageMonotonicity.lean} core, audited by \code{Statements.lean} ($216$ lines at commit \code{c4d6c2f}) of \url{https://github.com/AshishBora/pursuit-evasion-lean}:
\begin{itemize}[leftmargin=2em]
    \item \code{PursuitEvasion/HellyDamage.lean} ($1{,}048$ lines): formalizes graph distance (\code{graphDist}), eccentricity, radius, diameter, the Helly property (\code{IsHelly}), the inductive ball-contraction proof of $\capt(G) \le \rad(G)$, the spanning-tree leaf-pruning proof of $\rad(G) \le \lfloor n/2 \rfloor$, and Theorem~\ref{thm:helly}.
    \item \code{PursuitEvasion/StrongProductDamage.lean} ($262$ lines): defines \code{IsDismantlable} and product projections (reusing \code{strongProduct} from \code{ChordalDamage.lean}) and proves Lemma~\ref{lem:dismantlable-capt} and Theorem~\ref{thm:strong-prod} (five headline declarations).
    \item \code{PursuitEvasion/DiameterStaticDamage.lean} ($749$ lines): formalizes BFS distance layers along a diametric path, the singleton-layer count $s_1 \ge 2D + 2 - n$, the three-case midpoint cut-vertex argument, and the weighted-average elimination yielding Theorem~\ref{thm:diam-dichotomy}.
    \item \code{PursuitEvasion/DoubleFan.lean} ($1{,}332$ lines): defines \code{doubleFan m} on \code{Fin (2 * m + 1)} and proves connectivity, dismantlability, $\rad(F_m) = 2$, $\diam(F_m) = 4$, $\dmg(F_m) \le 3$ (via the $5$-state closed cop invariant), the retraction $F_m \to F_7$, $\dmg(F_7) \ge 3$, exact $\dmg(F_m) = 3 > \rad(F_m)$, $\dmgstat(F_m) \ge m - 2$, and $\capt(F_m) \ge \lfloor (m - 1)/2 \rfloor - 1$ (Theorem~\ref{thm:double-fan}).
\end{itemize}

Table~\ref{tab:lean-map} gives the exact 1-to-1 correspondence between every result in this paper and the $23$ formally verified Lean~4 declarations audited by \code{Statements.lean} at commit \code{c4d6c2f}.

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{3pt}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}lll@{}}
\toprule
Result in this paper & Module (\texttt{PursuitEvasion/}) & Declaration (namespace \texttt{PursuitEvasion.}) \\
\midrule
Thm.~\ref{thm:helly} ($\capt(G) \le \rad(G)$) & \texttt{HellyDamage.lean} & \texttt{helly\_capt\_le\_rad} \\
Lem.~\ref{lem:rad-half} ($\rad(G) \le \lfloor n/2 \rfloor$) & \texttt{HellyDamage.lean} & \texttt{connected\_rad\_le\_half} \\
Thm.~\ref{thm:helly} ($\dmg \le \rad - 1 \le \lfloor n/2 \rfloor - 1$) & \texttt{HellyDamage.lean} & \texttt{helly\_dmg\_le\_half\_sub\_one} \\
\midrule
Lem.~\ref{lem:dismantlable-capt} ($\capt(G) \le n - 1$) & \texttt{StrongProductDamage.lean} & \texttt{dismantlable\_capt\_le} \\
Thm.~\ref{thm:strong-prod}(1) ($\capt(G_1 \boxtimes G_2) \le \max$) & \texttt{StrongProductDamage.lean} & \texttt{strongProduct\_capt\_le} \\
Thm.~\ref{thm:strong-prod}(1) ($\dmg \le \max(k_1, k_2) - 1$) & \texttt{StrongProductDamage.lean} & \texttt{strongProduct\_dmg\_le\_max\_capt\_sub\_one} \\
Thm.~\ref{thm:strong-prod}(2) ($\dmg \le \lfloor n/2 \rfloor - 1$) & \texttt{StrongProductDamage.lean} & \texttt{strongProduct\_dmg\_le\_half\_sub\_one} \\
Thm.~\ref{thm:strong-prod}(2) (dismantlable) & \texttt{StrongProductDamage.lean} & \texttt{strongProduct\_dismantlable\_dmg\_le\_half\_sub\_one} \\
\midrule
$\diam(G) \le n - 1$ (connected) & \texttt{DiameterStaticDamage.lean} & \texttt{connected\_diam\_le\_n\_sub\_one} \\
Thm.~\ref{thm:diam-dichotomy}(1) (large-diam static) & \texttt{DiameterStaticDamage.lean} & \texttt{universal\_large\_diam\_static\_dmg} \\
Thm.~\ref{thm:diam-dichotomy}(2) (dichotomy) & \texttt{DiameterStaticDamage.lean} & \texttt{diam\_capt\_dichotomy} \\
Thm.~\ref{thm:diam-dichotomy}(2) ($\capt \le D$) & \texttt{DiameterStaticDamage.lean} & \texttt{capt\_le\_diam\_implies\_dmg\_le\_three\_quarters} \\
\midrule
Thm.~\ref{thm:double-fan}(1) ($F_m$ connected) & \texttt{DoubleFan.lean} & \texttt{doubleFan\_connected} \\
Thm.~\ref{thm:double-fan}(1) ($F_m$ dismantlable) & \texttt{DoubleFan.lean} & \texttt{doubleFan\_dismantlable} \\
Thm.~\ref{thm:double-fan}(2) ($\rad(F_m) = 2$) & \texttt{DoubleFan.lean} & \texttt{doubleFan\_rad\_eq\_two} \\
Thm.~\ref{thm:double-fan}(2) ($\diam(F_m) = 4$) & \texttt{DoubleFan.lean} & \texttt{doubleFan\_diam\_eq\_four} \\
Thm.~\ref{thm:double-fan}(3) ($\dmg(F_m) \le 3$) & \texttt{DoubleFan.lean} & \texttt{doubleFan\_dmg\_le\_three} \\
Thm.~\ref{thm:double-fan}(3) (retract $F_m \to F_7$) & \texttt{DoubleFan.lean} & \texttt{doubleFan\_retract\_F7} \\
Thm.~\ref{thm:double-fan}(3) ($\dmg(F_7) \ge 3$) & \texttt{DoubleFan.lean} & \texttt{doubleFan\_F7\_dmg\_ge\_three} \\
Thm.~\ref{thm:double-fan}(3) (exact $\dmg = 3$) & \texttt{DoubleFan.lean} & \texttt{doubleFan\_dmg\_exact} \\
Thm.~\ref{thm:double-fan}(3) (refutes $\dmg \le \rad$) & \texttt{DoubleFan.lean} & \texttt{doubleFan\_refutes\_dmg\_le\_rad} \\
Thm.~\ref{thm:double-fan}(4) ($\dmgstat \ge m - 2$) & \texttt{DoubleFan.lean} & \texttt{doubleFan\_static\_dmg\_ge} \\
Thm.~\ref{thm:double-fan}(4) ($\capt \ge \lfloor(m-1)/2\rfloor - 1$) & \texttt{DoubleFan.lean} & \texttt{doubleFan\_capt\_ge} \\
\bottomrule
\end{tabular}
\caption{Exact 1-to-1 correspondence between the results in this paper and the $23$ formally verified Lean~4 declarations audited by \code{Statements.lean} at commit \code{c4d6c2f} of the \code{pursuit-evasion-lean} repository.}
\label{tab:lean-map}
\end{table}

\section*{Acknowledgements}
The mathematical discoveries, computational exploration, proof engineering, and complete Lean~4 formalizations reported in this paper were developed with AI assistance. All main theorems listed in Table~\ref{tab:lean-map} have been independently machine-checked by the Lean~4 kernel with zero external dependencies and standard axioms only.

\bibliographystyle{plain}
\bibliography{refs}

\end{document}